\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype}
\usepackage[unicode,breaklinks,hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={Uniform calibrated mergers of four Jordan blocks under the Aluthge transform},pdfauthor={Robert Barritz},pdfsubject={Preprint; Version 1; edition 2 November 2026; provisional candidate results}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\T}{\mathcal T}
\newcommand{\CC}{\mathcal C}
\newcommand{\G}{\mathcal G}
\newcommand{\Zref}{\mathcal Z}
\newcommand{\up}{\operatorname{up}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\knorm}[1]{\norm{#1}_{K^{-1}}}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\dd}{\mathrm d}
\newcommand{\calC}[2]{C_{#1,#2}}
\newcommand{\suppname}{\nolinkurl{ALUTHGE_FOUR_BLOCK_MERGERS_SUPPORT_VERSION_1.zip}}
\PaperTitle{Uniform calibrated mergers of four Jordan blocks under the Aluthge transform}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{2 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Four fixed Jordan blocks are joined by three positive links of maximum size
$\mu$. For ordinary half-Aluthge iteration, we derive a calibrated positive
bidiagonal reference and an estimate
$C[(m_0+1)^{-\rho}+\mu^\eta]$, uniform over all integer observation times
$m\ge m_0$, for every fixed $0<\rho<1/2$ and some constructible $\eta>0$.
The matrix comparison is in a specified moving triangular gauge. Its
constants do not involve link ratios, exponent gaps or merger waiting times.
Three entrance amplitudes leave two transition parameters after time
translation. The entry argument divides higher entries by their first-link
paths and orders the resulting coordinates by the cuts they cross; the
longest class retains forcing from lower classes. Polynomial fifth-order
prefix bounds and non-expansive logarithmic comparison then control the
whole future. An exact cut product and cooperative comparison identify
calibrated profiles for all six strict merger orders. These include two
disjoint early pairs with equal outer clocks. General constants have
terminating constructions but have not been evaluated as practical accuracy
certificates.
\end{abstract}
\PaperAssuranceStatus{The results are provisional candidates supported by
the conventional argument in this paper and finite exact and floating
diagnostics. An outside AI review of the precursor manuscript found no
mathematical defect in its
examined scope. Its fresh-context reconstruction and a subsequent focused
readback found the repaired passages reconstructible for specialists;
reading-order and examination limits are recorded in the support.
No human mathematical
examination or formal verification of the general theorem is recorded.
The argument still lacks verification sufficient to treat the results as
established; AI review and finite checks do not provide that assurance.}
\section{Introduction}\label{sec:introduction}

When several Jordan blocks are connected by small entries, convergence of
Aluthge iteration leaves a further question: which blocks merge first, on
what time scales, and with what calibrated profiles? General matrix
convergence is known \cite{HT,APS}. Here the transform parameter remains
fixed at one half, while three joining entries tend to zero. This is
different from approximations obtained by varying the transform parameter,
such as Izumi's matrix flow \cite{Izumi}.

Here a \emph{core} is an isolated block's limiting rescaled profile;
an \emph{entrance} specifies the leading past size of a reference link.
A merger \emph{clock} $\kappa$ denotes times of order
$\varepsilon^{-\kappa}$ as a small parameter $\varepsilon$ tends to zero.
Calibration prescribes the profile amplitude from the initial data.
Nilpotent-orbit cores and their moment-map geometry are classical
\cite[Proposition 2.21]{SV}; continuous-flow asymptotics are related context
\cite[Theorem 5.2]{SV}. The present estimate concerns the fixed half
transform along a degenerating family of three joining entries.

The one-link crossover and the separated, balanced and transition problems
for three blocks were studied in \cite{OneLink,Separated,Balanced,Transition}.
The quantitative three-block estimate in \cite{Quantitative} controls the
entire future by a positive power of the weak-entry parameter. It provides
the closest starting point for the present result. We retain its energy,
path-ratio and non-expansive logarithmic methods, and give a uniform
four-block statement together with calibrated strict merger hierarchies.
No new general convergence theorem or general principle of polynomial
variational growth is claimed.

The new entry difficulty is visible before any merger occurs. At three
zero cuts, higher coordinates lie in six classes:
\[
  1,\ 2,\ 3
  \quad\longrightarrow\quad
  12,\ 23
  \quad\longrightarrow\quad
  123.
\]
The longest class is forced by products of lower classes. Treating the
three links as independent first variations misses those terms. More
seriously, one cannot assume a small relative-coordinate tube in order to
prove entry into that tube. We instead extract the exact zero-cut
coefficients first. They are globally polynomial in the cross coordinates,
linear in their own highest class, and have coefficients depending only on
the disconnected internal background. This permits a finite ordered
induction without a prior bound on the unknown cross ratios.

Three cut divisions followed by a parameter Hessian require fifth-order
matrix derivatives. Cubic tangency of the matrix map and energy decay make
their growth polynomial in the prefix length. A small power-scale prefix
then supplies relative entry, and logarithmic non-expansion carries that
error over arbitrarily long intermediate intervals. This gives the
uniform comparison of Theorem~\ref{thm:main}.

For separated profiles, a different bridge is needed: an exact product
constant alone does not prove matching. The weighted cut-product device is
already present in \cite[Section 4 and Corollary 6.2]{Separated}.
We combine it with cooperative comparison of the two components obtained
by deleting a final cut. This controls both the accumulated effect of
that cut and the component shapes. It proves a calibrated final-cut
matching lemma and hence all six strict cut orders, representing five
binary trees. At tied final events, the claim is the uniform joint
reference, not a binary tree selected by a tie-break.

The proof is organized around these two bridges. Section~\ref{sec:results}
states the main comparison and its two-parameter specialization.
Sections~\ref{sec:entry}--\ref{sec:reference} prove entry, prefix control and
the three-entrance reference. Section~\ref{sec:comparison} performs the
all-time comparison and assembles the bound. Section~\ref{sec:hierarchy}
derives the calibrated hierarchies. Appendix~\ref{app:interfaces} supplies
the dimension-only matrix interfaces, with their relation to
\cite[Sections 3--5]{Quantitative}; Appendix~\ref{app:constants} gives the
finite constant-construction recipe.

The intended readers are specialists familiar with polar and Cholesky
factorization, analytic matrix calculus and finite-dimensional ODEs.
Effective real algebraic geometry is used only for constructibility of
constants. The dated source assessment is bounded and does not certify
exhaustive novelty.

\section{Setup and main comparison}\label{sec:results}

All matrices are real, and matrix norms are Frobenius norms unless indicated
otherwise. For $A=U|A|$ invertible, the half-Aluthge transform is
$\Delta(A)=|A|^{1/2}U|A|^{1/2}$.
Let $J_k$ have unit first superdiagonal and put
\[
 (W_k)_{i,i+1}=2\sqrt{i(k-i)},\qquad J_1=W_1=0.
\]
Fix positive integers $(k_1,k_2,k_3,k_4)=(p,q,r,s)$, write
$n=p+q+r+s$, and let $c_1=p,c_2=p+q,c_3=p+q+r$.
For strictly upper triangular $N$, define
\begin{equation}\label{eq:map}
 \T(N)=RNR^{-1},\qquad R^TR=|I+N|,
\end{equation}
where $R$ is upper triangular with positive diagonal. The nilpotence of $N$
makes $I+N$ invertible. If $H=|I+N|^{1/2}$, then $U=HR^{-1}$ is orthogonal
and $\Delta(I+N)=U[I+\T(N)]U^T$. Iteration of this identity gives the
specified moving triangular gauge used below.

Put
\[
 \CC(Z)=Z^TZ-ZZ^T,\qquad
 \G(Z)=\frac12Z+\frac18[\up\CC(Z),Z],
\]
where $\up$ takes the strict upper part and half the diagonal. Define
\begin{equation}\label{eq:entrance-data}
 \gamma_j=\frac{k_j+k_{j+1}}4,\qquad
 \calC uv=\bigl[2^{u+v-2}(u-1)!(v-1)!\bigr]^{-1/2},
 \qquad C_j=\calC{k_j}{k_{j+1}}.
\end{equation}
The reference $\Zref_A$ is the unique entire \emph{positive bidiagonal}
solution of $Z'=\G(Z)$ whose internal first links tend to those of
$P=W_p\oplus W_q\oplus W_r\oplus W_s$ as $\tau\to-\infty$, and
\begin{equation}\label{eq:entrances}
 (\Zref_A)_{c_j,c_j+1}(\tau)\sim A_je^{\gamma_j\tau},\qquad j=1,2,3.
\end{equation}
Section~\ref{sec:reference} proves existence and uniqueness under these
limit-only conditions.

For $\delta_j>0$, start the actual iteration at
\begin{equation}\label{eq:initial}
 N_0=J_p\oplus J_q\oplus J_r\oplus J_s+
       \sum_{j=1}^3\delta_jE_{c_j,c_j+1},
 \qquad N_{m+1}=\T(N_m),
 \qquad \mu=\max_j\delta_j.
\end{equation}

\begin{theorem}[Uniform small-entry comparison]\label{thm:main}
For the fixed four sizes and every rational $0<\rho<1/2$, there are
computably constructible positive rational $C,\eta,\mu_*$ and an integer
$m_*\ge1$ such that, whenever $0<\mu\le\mu_*$ and $m_0\ge m_*$ is an integer,
\begin{equation}\label{eq:main}
 \sup_{\substack{m\ge m_0\\m\in\mathbb N}}
 \norm{\sqrt m\,N_m-\Zref_{(C_j\delta_j)_{j=1}^3}(\log m)}
 \le C\bigl[(m_0+1)^{-\rho}+\mu^\eta\bigr].
\end{equation}
The constants depend only on the sizes and $\rho$. No lower bound on an
individual link or a ratio of links is required.
\end{theorem}

The choices of $\mu$ and $m_0$ are independent. In particular, no exponent
gap or merger waiting duration enters the constants. A real
$\rho\in(0,1/2)$ is covered by choosing a rational $\rho'\in(\rho,1/2)$
and weakening its estimate. Constructibility does not mean that the
constants have been evaluated, are small, or are practical tolerance bounds.
The endpoint rate and optimality of $\eta$ are not asserted.

\begin{corollary}[Two transition parameters]\label{cor:transition}
Fix $\kappa,a_1,a_2,a_3>0$, and put
$\overline A=\max(1,a_1,a_2,a_3)$. For $L=\log(1/\varepsilon)$, let
\[
 \delta_1=a_1\varepsilon^{\kappa\gamma_1+d_1},\quad
 \delta_2=a_2\varepsilon^{\kappa\gamma_2+d_2},\quad
 \delta_3=a_3\varepsilon^{\kappa\gamma_3}.
\]
Choose $0<d_*\le\kappa\min_j\gamma_j/2$. Uniformly for
$|d_1|,|d_2|\le d_*$, sufficiently small $\varepsilon$ and $m_0\ge m_*$,
the left side of~\eqref{eq:main}, with its reference replaced by
\[
 \Zref_{(C_1a_1e^{-d_1L},\,C_2a_2e^{-d_2L},\,C_3a_3)}
                       (\log m-\kappa L),
\]
is at most $C'[(m_0+1)^{-\rho}+\varepsilon^{\nu\eta}]$, where
\[
 \nu=\kappa\min_j\gamma_j/2,\qquad C'=C\overline A^\eta,\qquad
 0<\varepsilon\le\varepsilon_*=
 \min\{1,(\mu_*/\overline A)^{1/\nu}\}.
\]
\end{corollary}
\begin{proof}
Time translation multiplies entrance $A_j$ by $e^{\gamma_jt}$, so the
reference identity is exact. With the stated $\overline A$,
$\mu\le\overline A\varepsilon^\nu$ throughout the gap window.
Apply Theorem~\ref{thm:main} and use $\overline A^\eta\ge1$.
Rational upper and positive lower bounds for
these data give effective specialized thresholds if desired.
\end{proof}

Arbitrary paths or shrinking envelopes in the two-dimensional gap window
select subsets of the same estimate. Neither $d_jL$ nor its limit needs
to be prescribed. Final-cut matching and the strict merger hierarchies are
stated in Section~\ref{sec:hierarchy}.

\begin{example}\label{ex:2112}
For $(p,q,r,s)=(2,1,1,2)$,
$(\gamma_1,\gamma_2,\gamma_3)=(3/4,1/2,3/4)$ and
$(C_1,C_2,C_3)=(1/\sqrt2,1,1/\sqrt2)$.
The common clock $\kappa=2$ has base powers $(3/2,1,3/2)$.
Thus the two-parameter reference has entrances
$(a_1e^{-d_1L}/\sqrt2,a_2e^{-d_2L},a_3/\sqrt2)$ at time $\log m-2L$.
If instead all three powers are $3/2$, the two outer pairs merge on clock
$2$, while the last middle merger has clock $7/3$ and entrance
$a_1^{2/3}a_2a_3^{2/3}/8$. Section~\ref{subsec:two-pairs} proves this
calibration, including the equal outer clocks.
\end{example}

\subsection*{Notation used in the proof}

The following table separates the main objects from constants carrying
similar letters. Detailed definitions occur in the indicated sections.
\begin{center}\small
\begin{tabular}{p{.27\textwidth}p{.65\textwidth}}
\toprule
Notation & Meaning\\
\midrule
$N_m,\ Q_m,\ Z_m$
 & Actual triangular iterate, shifted integer time and rescaled iterate.\\
$W_k,\ P,\ \mathcal Z_A$
 & Single-block core, disconnected core and entire positive reference.\\
$x_i,\ r_{ij},\ \sigma_{ij},\ S,\ U_I$
 & First links, path ratios, their weighted versions, total weighted norm
   and norm of one cut class (Section~\ref{sec:entry}).\\
$K_k,\ \norm{\cdot}_{K_k^{-1}}$
 & The $(k-1)$-dimensional tridiagonal matrix and its logarithmic norm;
   $K=K_n$ in the full system.\\
$C_{u,v},\ C_j,\ C$
 & Exact entrance constants, their original-cut values and the final
   comparison bound, respectively.\\
$U_{\mathrm j},\ U_I,\ \mathcal W_t$
 & Matrix-jet growth exponent; cut-class norm; full event profile
   (Sections~\ref{sec:entry}, \ref{sec:hierarchy} and Appendix~\ref{app:constants}).\\
$H_m,\ H_{\mathrm e},\ H_k,\ H_{\mathrm{inv}}$
 & Higher-diagonal matrix; entrance bound; diagonal background matrix;
   reciprocal-growth exponent. Their subscripts specify their roles.\\
$\mathcal P_c,\ q_c,\ \kappa_c,\ \kappa_{\mathrm{mid}},\ \mathfrak h_j$
 & Weighted cut product, power sum, final clock, intermediate clock and
   scalar Green-function quantity (Section~\ref{sec:hierarchy}).\\
\bottomrule
\end{tabular}
\end{center}

\section{Entry through the three cut classes}\label{sec:entry}

Write $Q_m=m+1$, $Z_m=\sqrt{Q_m}N_m$, and
$M_t(Z)=\sqrt{1+t^2}\T(tZ)/t$, with $M_0(Z)=Z$.
Then $Z_{m+1}=M_{Q_m^{-1/2}}(Z_m)$. The dimension-only bounds in
Appendix~\ref{app:interfaces} give a fixed integer $B\ge1$ with
$\norm{Z_m},\norm{W_n}\le B$ on the signed parameter cube $[-1,1]^3$.
For first links $x_i$ define
\[
 \Pi_{ij}=\prod_{i\le k<j}x_k,\qquad
 Z_{ij}=r_{ij}\Pi_{ij},\qquad r_{i,i+1}=1,
\]
and, for $j-i\ge2$, put
\begin{equation}\label{eq:relative-norm}
 \sigma_{ij}=B^{j-i-1}r_{ij},\qquad S=\sum_{j-i\ge2}|\sigma_{ij}|.
\end{equation}
The ratios have analytic removable values at zero cuts. This follows by
dividing the exact map before estimating its remainder; the path-division
proof is in Lemma~\ref{lem:interfaces}.
Write $S_M(\delta)$ for $S$ evaluated at the rescaled iterate and its
extended ratios with initial joining parameters $\delta=(\delta_1,\delta_2,\delta_3)$.
In particular, $S_M(0)$ uses the removable path-ratio values at the three
zero parameters. It need not vanish when the corresponding matrix entries
vanish.

\subsection{The exact polynomial structure}

An interval $[i,j)$ is classified by the original cuts it crosses. The
internal class is $0$; the other six are $1,2,3,12,23,123$.
There is no class $13$, since intervals are contiguous.
Write $\mathcal I=\{1,2,3,12,23,123\}$ for these nonempty cut sets,
with $12$ denoting $\{1,2\}$ and similarly for the other abbreviations.
Let $\boldsymbol\sigma_I$ collect the higher weighted ratios whose paths
cross exactly the cut set $I$, and set
$U_I=\norm{\boldsymbol\sigma_I}_1=\sum_{[i,j)\text{ in class }I}|\sigma_{ij}|$.
Use $y$ for the internal state coordinates: internal first-link
displacements from $P$, together with internal weighted ratios.
Here $P_{\mathrm{int}}$ denotes the vector of internal first links of $P$.
We use the norm
\[
 \norm y=\norm{x_{\mathrm{int}}-P_{\mathrm{int}}}_2+
             \sum_{\text{internal }[i,j)}|\sigma_{ij}|.
\]
The internal first links are positive on the charts used below.

\begin{lemma}[Three-cut filtration]\label{lem:filtration}
For the ratio update induced by $M_t$, evaluated at the three zero cuts,
each class $I\in\mathcal I$ has the form
\[
 \boldsymbol\sigma_I^+
 =A_I(y,t)\boldsymbol\sigma_I+
   F_I\bigl(y,t;(\boldsymbol\sigma_J)_{J\in\mathcal I,\ J\subsetneq I}\bigr)
   +c_I(y,t).
\]
Here $F_I$ is a finite polynomial with no constant term, and is zero for
$I=1,2,3$. In every monomial its variable cut sets are pairwise disjoint
and contained in $I$; fixed joining components may supply the remaining
cuts. Thus the dependence is linear in the own-class vector and
multi-affine in proper lower-class vectors. All coefficients depend only
on $y,t$. The identity holds for arbitrary finite cross-ratio values.
\end{lemma}
\begin{proof}
In formal cut variables $\xi_1,\xi_2,\xi_3$, the input is
\[
 Z=Z_0+\xi_1V_1+\xi_2V_2+\xi_3V_3+
       \xi_1\xi_2V_{12}+\xi_2\xi_3V_{23}+\xi_1\xi_2\xi_3V_{123}.
\]
The full adjacent vectors $V_j$ include the joining component fixed at one.
The vectors $V_{12},V_{23},V_{123}$ have only higher-coordinate components.
For any analytic matrix map $\Phi$,
\begin{align}\label{eq:cut-coefficients}
 [\xi_1]\Phi&=D\Phi[V_1],\notag\\
 [\xi_1\xi_2]\Phi&=D\Phi[V_{12}]+D^2\Phi[V_1,V_2],\\
 [\xi_1\xi_2\xi_3]\Phi
 &=D\Phi[V_{123}]+D^2\Phi[V_1,V_{23}]
       +D^2\Phi[V_{12},V_3]+D^3\Phi[V_1,V_2,V_3].\notag
\end{align}
All derivatives are at $Z_0$. Symmetry cancels Taylor's factorials.
The analogous formula gives class $23$. There is no $D^2\Phi[V_2,V_{13}]$
term. After removable numerator division, the first-link denominator at
the zero cuts is a product of positive multipliers evaluated on $Z_0$.
It is independent of every cross ratio, by~\eqref{eq:multiplier}.
Thus it preserves the degree statements.

Each selected cut degree occurs once. In particular, a highest-class
coordinate cannot multiply another crossing coordinate without repeating
a cut. The coefficient extraction uses finitely many derivatives at the
block-diagonal matrix, so the resulting polynomial identity is exact
even when the neighborhood in nonzero cuts shrinks with the cross vector.
\end{proof}

Valid lower-class forcing polynomials are
\begin{align}\label{eq:majorants}
 P_1=P_2=P_3&=0,\notag\\
 P_{12}&=U_1+U_2+U_1U_2,\qquad
 P_{23}=U_2+U_3+U_2U_3,\notag\\
 P_{123}&=U_{12}+U_{23}+U_1U_{23}+U_{12}U_3+U_1+U_2+U_3\\
 &\hspace{12mm}+U_1U_2+U_1U_3+U_2U_3+U_1U_2U_3.\notag
\end{align}
The term $U_1U_3$ uses the fixed joining component of $V_2$; it does not
require a class-$13$ matrix block. Conversely, $U_{12}U_{23}$ would repeat
cut $2$ and cannot occur.

For a concrete mixed term, take $(p,q,r,s)=(1,1,2,1)$.
At the core the first links are $(0,0,2,0)$.
Equation~\eqref{eq:ratio-field} gives
\begin{equation}\label{eq:mixed-example}
 r_{15}'=-\frac32r_{15}-r_{14}r_{35}.
\end{equation}
The terms $\overline c_{13}=-4r_{14}$ and
$\overline c_{45}=4r_{35}$ each supply half the negative product.
Singleton blocks therefore do not remove the mixed derivative.

\subsection{Bounding coefficients before trajectories}

\begin{lemma}[Zero-parameter entry]\label{lem:zero-entry}
For every rational $0<\rho<1/2$, effective constants $A_{\mathrm z},N_{\mathrm z}$
satisfy
\[
 S_M(0)\le A_{\mathrm z}Q_M^{-\rho},\qquad M\ge N_{\mathrm z}.
\]
\end{lemma}
\begin{proof}
Use the internal-coordinate box
$|x_i-P_{i,i+1}|\le1/4$, $|\sigma_{\mathrm{internal}}|\le1/4$
componentwise. Internal first links are at least $7/4$.
For coefficient extraction allow each cross $\sigma$ and cut first link
to range in $[-1,1]$. Reconstructed matrix arguments have norm at most
$B_Z=n(B+1)^{n-1}$. Take $|t|\le(16B_Z)^{-1}$.
Then $I+tZ$ has singular values in $[15/16,17/16]$.
The rescaled first multipliers lie between $1/2$ and $2$, so every
internal divided denominator has an explicit positive margin.

All coefficient and induced class-operator bounds here are in the weighted
$\sigma$ coordinates just defined. Extract the finitely many coefficients
in~\eqref{eq:cut-coefficients}
by zero/unit basis evaluations or derivatives. They are analytic algebraic
functions of the internal coordinates and $t$. The local form is
\[
 M_t=\mathrm{id}+t^2\G+t^3\mathcal R_t.
\]
Bound their $t^3$ remainders and the first internal derivatives of their
$t^2$ coefficients on that compact box. This defines a common constant
$C_{\mathrm z}$; Appendix~\ref{app:constants} makes the bound effective.
Only the coefficient extraction uses a compact cross-coordinate set.
Lemma~\ref{lem:filtration} then gives the estimate for every finite
cross vector, without assuming the unknown trajectory is bounded.

At the core the cubic constant terms in higher outputs vanish, since
$\G$ preserves bidiagonal matrices, including variations in all three
pure joining directions. Their perturbations cost the internal
displacement $\norm y$. The own-class coefficient is
$I+t^2L_I+O(t^2\norm y+t^3)$. The layer operator
\eqref{eq:layer} has a surviving source only when its crossed cuts are a
subset of those of its target: otherwise its coefficient contains the
square of a zero cut link. Restriction to a fixed class removes only
nonnegative recipients from a column. Hence $L_I$ is Metzler with column
sums at most $-1/2$.

Beyond a fixed threshold, its Euler diagonal is nonnegative. With
$Q=Q_m$, the preceding coefficient bounds give simultaneously
\begin{align}\label{eq:class-step}
 U_I^+\le{}&
 \left[1-\frac1{2Q}
       +\frac{C_{\mathrm z}(\norm y+Q^{-1/2})}{Q}\right]U_I\notag\\
 &+\frac{C_{\mathrm z}}Q(\norm y+P_I)
       +\frac{C_{\mathrm z}}{Q^{3/2}}(1+P_I).
\end{align}
No term on the second line contains $U_I$.

Set $b=(\rho+1/2)/2$. Disconnected convergence in
Lemma~\ref{lem:interfaces} gives $\norm{y_m}\le A_0Q_m^{-b}$.
Choose $N_{\mathrm z}$ so that the background is in the stated box and
$C_{\mathrm z}(A_0Q^{-b}+Q^{-1/2})\le1/2-b$ thereafter.
The elementary induction
\begin{equation}\label{eq:scalar}
 u^+\le(1-b/Q)u+FQ^{-1-\rho}
 \quad\Longrightarrow\quad
 u_m\le A Q_m^{-\rho},\qquad
 A\ge\max(u_NQ_N^\rho,F/(b-\rho)),
\end{equation}
uses $(1+1/Q)^{-\rho}\ge1-\rho/Q$.
Apply it first to classes $1,2,3$, then to $12,23$.
Every monomial in $P_{123}$ now has at least one factor $Q^{-\rho}$
and bounded remaining factors, so the same induction controls $123$.
The finite initial cut jets at $N_{\mathrm z}$ are algebraic; they can
also be bounded by Section~\ref{sec:prefix}, whose proof uses only energy.
There is no circular entry assumption. Add the finitely many bounds,
including the internal ones. Empty classes need no separate argument.
\end{proof}

\section{A polynomial finite prefix}\label{sec:prefix}

The extension from two cuts to three requires one extra derivative, but it
must be controlled on the whole signed cube. Analyticity at each fixed
prefix would not justify choosing a prefix that grows as the links shrink.

\begin{lemma}[Fifth-order matrix jets]\label{lem:jets}
There are effective $A_X\ge1$ and an integer $U_{\mathrm j}\ge1$ such that
\[
 \sup_{\delta\in[-1,1]^3}\norm{D_\delta^kN_M(\delta)}
       \le A_XQ_M^{U_{\mathrm j}},\qquad 0\le k\le5.
\]
Derivative norms are full multilinear operator norms from Euclidean
parameter space to Frobenius matrix space.
\end{lemma}
\begin{proof}
On this cube the initial energy is $n-4+\sum\delta_j^2\le n-1$.
On the compact strictly upper triangular ball
$\norm N\le B_0=\lceil\sqrt{n-1}\rceil$,
\[
 \norm{(I+N)^{-1}}_{\mathrm{op}}
       \le\Sigma_{\mathrm{inv}}=\sum_{\ell=0}^{n-1}B_0^\ell.
\]
Root, Cholesky and inverse therefore have analytic derivatives with
effective bounds. Since $R'(0)[N]=N/2$, one has
$\T(tN)=tN+(t^2/2)[N,N]+O(t^3)=tN+O(t^3)$.
Polarization gives $D\T(0)=I$, $D^2\T(0)=0$.
If $H_3$ bounds $D^3\T$, energy decay yields
\begin{equation}\label{eq:variational}
 \norm{D\T(N_m)}\le1+\frac{a_{\mathrm d}}{Q_m},
 \qquad a_{\mathrm d}=H_3C_E/2.
\end{equation}
Choose $J_{\mathrm d}\ge1$ bounding $D^j\T$, $2\le j\le5$.
For $Y_k=\sup_\delta\norm{D_\delta^kN_m}$, the additional chain-rule line is
\begin{align}\label{eq:fifth-jet}
 Y_5^+\le{}&(1+a_{\mathrm d}/Q)Y_5\\
 &+J_{\mathrm d}(5Y_1Y_4+10Y_2Y_3+10Y_1^2Y_3
             +15Y_1Y_2^2+10Y_1^3Y_2+Y_1^5).\notag
\end{align}
The first four lines, and the explicit constants for all five, are given
in Appendix~\ref{app:constants}. Initially $Y_1=1$, because the three
initial cut directions are orthonormal, and $Y_k=0$ for $k\ge2$.
Choose an integer $D_{\mathrm j}\ge\lceil a_{\mathrm d}\rceil+2$ and
$s_k=kD_{\mathrm j}-1$. Every source monomial in line $k$ has exponent
at most $s_k-1$. The increment
$(Q+1)^{s_k}-Q^{s_k}\ge s_kQ^{s_k-1}$ pays that source.
Simultaneous induction gives polynomial bounds for all five lines;
$U_{\mathrm j}=5D_{\mathrm j}$ suffices. This is the polynomial-accumulation argument
of \cite[Lemma 4.3]{Quantitative}, with the fifth line and all three
parameter directions retained.
\end{proof}

Let $f_{i,M}$ be the positive multiplier of the initial first link in
$(N_M)_{i,i+1}$, including its divided value at a zero cut.
Writing $\ell_i(N)=\log(R_{ii}/R_{i+1,i+1})$, its value and first derivative
vanish at zero. A second-derivative bound and energy summation give effective
$b_{\mathrm m}\ge1$, $c_{\mathrm m}=2^{-2b_{\mathrm m}}$ with
\begin{equation}\label{eq:positive-multiplier}
 f_{i,M}\ge c_{\mathrm m}Q_M^{-b_{\mathrm m}}
                      \quad(\delta\in[-1,1]^3).
\end{equation}
Indeed $|\ell_i(N)|\le L_\ell\norm N^2$ and
$\sum_{m<M}Q_m^{-1}\le1+\log Q_M$; take
$b_{\mathrm m}\ge L_\ell C_E$ and use $e<4$.

Define the squared-link calibration vector $\mathfrak a_M(\delta)$.
At an internal link it is $\log((Z_M)_{i,i+1}^2/P_{i,i+1}^2)$;
at cut $j$ it is
\begin{equation}\label{eq:calibration-vector}
 \log\frac{(Z_M)_{c_j,c_j+1}^2}
              {C_j^2\delta_j^2Q_M^{2\gamma_j}}.
\end{equation}
The cut quotient is interpreted by its positive multiplier at zero.
Let $K=K_n$ have diagonal one and neighboring entries $-1/2$.
Its eigenvalues satisfy
\[
 \lambda=1-\cos(\pi/n)\ge n^{-2},\qquad
 \Lambda=1+\cos(\pi/n)<2.
\]

\begin{lemma}[Relative prefix bound]\label{lem:prefix}
Effective $A_{\mathrm p}\ge1$ and integer $k_{\mathrm p}\ge1$ satisfy
\begin{equation}\label{eq:prefix}
 S_M(\delta)+
 \knorm{\mathfrak a_M(\delta)-\mathfrak a_M(0)}
 \le S_M(0)+A_{\mathrm p}Q_M^{k_{\mathrm p}}\sum_{j=1}^3\delta_j^2
\end{equation}
on the entire signed cube.
\end{lemma}
\begin{proof}
If $[i,j)$ crosses original cut set $I$, whole-cut invariance gives
\[
 (N_M)_{ij}=\prod_{a\in I}\delta_a\,g_{ij,M}(\delta),\qquad
 g_{ij,M}=\int_{[0,1]^I}(\partial_I N_M)_{ij}
                  (\text{scaled crossed coordinates})\,\dd s.
\]
Derivatives of $g$ through order two use at most $|I|+2\le5$
matrix derivatives. The scaling maps have norm at most one, so
Lemma~\ref{lem:jets} bounds them uniformly.
The same bound holds for $f_{i,M}$ and its first two derivatives.
Together with~\eqref{eq:positive-multiplier}, reciprocal differentiation
therefore gives polynomial bounds for the second derivatives of
\[
 r_{ij,M}=Q_M^{-(j-i-1)/2}g_{ij,M}
                      \prod_{i\le k<j}f_{k,M}^{-1}.
\]
Explicit common quotient and calibration bounds are in
Appendix~\ref{app:constants}. Calibration depends on the parameters through
$2\log f_{i,M}$ plus constants: the initial cut logarithm has canceled
\emph{before} differentiation.

A diagonal sign conjugation constant on each side of a cut reverses just
that initial parameter. Root, positive-diagonal Cholesky and $\T$ intertwine
the conjugation. A ratio's numerator and path product have the same
character, so every extended ratio and multiplier is even in each
parameter. Their gradients at zero vanish, as does the calibration gradient.
Apply Taylor's integral formula componentwise. Use
$||u|-|v||\le|u-v|$ only afterwards in the sum $S_M$.
The resulting Hessian bound proves~\eqref{eq:prefix}; no derivative of
the nonsmooth absolute-value sum is taken.
\end{proof}

\section{The reference and its calibrated entrance}\label{sec:reference}

\subsection{Three prescribed positive entrances}

For positive bidiagonal first links $x_i$, put $v_i=x_i^2/4$.
The reference equation becomes
\begin{equation}\label{eq:LV}
 v'=\diag(v)(\mathbf1-Kv),\qquad v_0=v_n=0.
\end{equation}
The box $0\le v_i\le i(n-i)$ is invariant, since
$K(i(n-i))=\mathbf1$. Thus $\norm{\Zref_A}\le B$ and
\begin{equation}\label{eq:ref-speed}
 \norm{\Zref_A'}\le V_B=(B+B^3)/2.
\end{equation}

\begin{lemma}[Three-entrance construction]\label{lem:reference}
For all $A_1,A_2,A_3>0$, the reference of~\eqref{eq:entrances} exists
and is unique in the entire positive bidiagonal class.
Effective constants $H_{\mathrm e},L_{\mathrm e},C_{\mathrm e},h_*>0$,
depending only on the four sizes, satisfy, with
$h_j(\tau)=A_je^{\gamma_j\tau}$ and $V_h=\sum_jh_j^2$,
\begin{equation}\label{eq:graded}
 \zeta\le H_{\mathrm e}V_h,\qquad
 x_{c_j}\le L_{\mathrm e}h_j,\qquad
 |x_{c_j}-h_j|\le C_{\mathrm e}h_jV_h
 \quad\text{if }\max_jh_j\le h_*.
\end{equation}
Here $\zeta$ is the Euclidean displacement of the internal first links
from $P$.
\end{lemma}
\begin{proof}
At $P$, internal first-link Jacobians are the symmetric stable blocks
in~\eqref{eq:ground-state}, with eigenvalues at most $-1$.
The cut rates are $\gamma_j$, because at a zero cut
\[
 \frac{\G_{c,c+1}}{x_c}
       =\frac12+\frac{x_{c-1}^2+x_{c+1}^2}{16};
\]
missing neighbors are zero. On $\zeta+\sum_jx_{c_j}\le1$, expand the
finite cubic polynomial to obtain an effective integer $C_0\ge1$ with
\begin{equation}\label{eq:ref-remainders}
 \norm{R_{\mathrm{int}}}\le C_0\Bigl(\zeta^2+\sum_jx_{c_j}^2\Bigr),
 \quad
 |R_{\mathrm{cut},j}|
       \le C_0\Bigl(\zeta+\sum_kx_{c_k}^2\Bigr)x_{c_j}.
\end{equation}
Internal equations are even in each cut. A cut equation is odd in its own
cut and even in the others, which accounts for the displayed factors.

Put $g=\min_j\gamma_j\ge1/2$ and choose
\[
 L_{\mathrm e}=2,\quad H_{\mathrm e}=1+16C_0L_{\mathrm e}^2,\quad
 C_{\mathrm e}=\frac{C_0L_{\mathrm e}(H_{\mathrm e}+L_{\mathrm e}^2)}{2g}.
\]
Choose a positive dyadic $h_*\le1$ so that
\begin{equation}\label{eq:ref-smallness}
 3H_{\mathrm e}h_*^2+3L_{\mathrm e}h_*\le\frac12,\quad
 24C_0H_{\mathrm e}h_*^2\le1,\quad
 3C_{\mathrm e}h_*^2\le\frac14.
\end{equation}
Start a cutoff solution at $-T$ with internal links $P$ and cuts $h_j(-T)$.
Under the first two provisional bounds in~\eqref{eq:graded},
the internal forcing is at most
$C_0(3H_{\mathrm e}^2h_*^2+L_{\mathrm e}^2)V_h$.
Stable convolution, weakened to $e^{-(\tau-s)/2}$, bounds its effect by
$2C_0(3H_{\mathrm e}^2h_*^2+L_{\mathrm e}^2)V_h
\le H_{\mathrm e}V_h/2$.
For a cut, variation of constants gives
\[
 |x_{c_j}-h_j|
 \le C_0L_{\mathrm e}(H_{\mathrm e}+L_{\mathrm e}^2)h_j
             \int_{-T}^{\tau}V_h(s)\,\dd s
 \le C_{\mathrm e}h_jV_h.
\]
Each squared exponential integrates with denominator at least $2g$.
The last condition in~\eqref{eq:ref-smallness} improves the cut bound to
$5h_j/4$. The domain bound has strict slack, so first exit proves
\eqref{eq:graded} uniformly in $T$.

For sufficiently early cutoffs the initial data lie in the invariant full
box. Bounded derivatives and diagonal compactness on finite time intervals
give an entire limiting solution. The graded bounds supply the exact past
limits and entrances; multiplicative evolution preserves positivity.
An empty internal space causes no change to the argument.

For uniqueness, let $v,w$ be two positive solutions with those limits and
set $\xi=\log v-\log w$. Exactly,
\begin{equation}\label{eq:log-nonexpansion}
 \frac12(\xi^TK^{-1}\xi)'
       =-\sum_i(\log v_i-\log w_i)(v_i-w_i)\le0.
\end{equation}
All past log ratios tend to zero, including the cut ratios by equivalent
entrances. The norm is therefore zero at every later time.
\end{proof}

The same construction with unused entrance coordinates omitted gives the
one- and two-entrance references for the proper subsystems used later.
Only subsystems of the original four blocks, or their coarsened pairs,
are needed; total dimension never increases.

\begin{lemma}[Order and future core]\label{lem:order}
Each squared link of the positive reference is nondecreasing in time,
and the reference tends to $W_n$ in the future. Setting a cut to zero gives, componentwise,
the lower reference formed by the two independent remaining components.
For an isolated two-block reference with entrance $h=Ae^{\gamma\tau}$,
its cut link is at least $k\min(h,1)$ for some $k>0$ depending only on
the two sizes.
\end{lemma}
\begin{proof}
Equation~\eqref{eq:LV} is cooperative: its off-diagonal derivatives are
$v_i/2$ or zero. The cutoff data used above have nonnegative time
derivative. Internal core links receive nonnegative cut forcing, and
sufficiently small cut links have positive growth.
The variational equation preserves that derivative cone. Hence cutoff
solutions, and their entire limit, are nondecreasing. Cooperative comparison
with the same cutoff data and one cut zero proves the lower-reference claim.

Let $v_i^*=i(n-i)$ and
\[
 \mathcal V(v)=\sum_i\{v_i-v_i^*-v_i^*\log(v_i/v_i^*)\}.
\]
Then $\mathcal V\ge0$ and
$\mathcal V'=-(v-v^*)^TK(v-v^*)$.
On a forward orbit from any finite time, its sublevel set and the full
box bound every component away from zero and infinity. Squared distance
to $v^*$ is integrable, and bounded derivatives give convergence to $v^*$.
The isolated cut lower bound can be seen explicitly for entrance $A=1$:
the positive continuous ratio $x_c(\tau)/\min(e^{\gamma\tau},1)$ tends
to $1$ in the past and to the positive full-core cut link in the future.
Its infimum is positive by compactness of the intervening finite interval.
For general $A$, uniqueness gives
$x_{A,c}(\tau)=x_{1,c}(\tau+\gamma^{-1}\log A)$,
which leaves the same lower-bound constant.
\end{proof}

\subsection{Exact calibration after every prefix}

At the three zero parameters, consider a cut joining original sizes $u,v$.
Let $d_M$ be the derivative of that first link with respect to its initial
joining entry, and $a_i(M)$ the unscaled internal first links in those
two background blocks. Give them weights $\theta_i=i/u$ on the left
and $\theta_{u+j}=(v-j)/v$ on the right. Then
\begin{equation}\label{eq:face-product}
 d_M\prod_{\mathrm{internal}}a_i(M)^{\theta_i}=1
                          \qquad\text{for every finite }M.
\end{equation}
Indeed, the exact first-link multiplier~\eqref{eq:multiplier} makes the
weighted diagonal logarithms telescope to $-\log R_{uu}$ on the left
and $\log R_{u+1,u+1}$ on the right. The joining derivative cancels
their sum; determinant one of each background Cholesky block removes
the mean terms. Initially all factors equal one.

The sum of the weights is $(u+v-2)/2=2\gamma_{u,v}-1$.
For $z_i=\sqrt{Q_M}a_i(M)$ and the corresponding core links $w_i$,
symmetry of the core products gives
\begin{equation}\label{eq:face-scaled}
 \frac{\sqrt{Q_M}d_M}{\calC uv\,Q_M^{\gamma_{u,v}}}
       =\prod_{\mathrm{internal}}(z_i/w_i)^{-\theta_i}.
\end{equation}
Here $\gamma_{u,v}=(u+v)/4$, and
$\prod w_i^{\theta_i}=[2^{u+v-2}(u-1)!(v-1)!]^{1/2}$.
An original cut sees only its adjacent two background blocks; the other
disconnected blocks do not affect the identity. A singleton gives an
empty product. This rederives the finite-prefix calibration used in
\cite[Section 4.3]{Quantitative}, with its earlier product basis in
\cite[Lemma 4.2]{Separated}.

Taking squared-link logarithms expresses every zero-cut calibration error
as a fixed weighted sum of internal errors. Lemmas~\ref{lem:zero-entry}
and~\ref{lem:prefix}, together with disconnected convergence, therefore give
effective $A\ge1,N_{\mathrm z},k_{\mathrm p}$ such that
\begin{equation}\label{eq:actual-entry}
 S_M(\delta)+\knorm{\mathfrak a_M(\delta)}
 \le A Q_M^{-\rho}+A Q_M^{k_{\mathrm p}}\sum_j\delta_j^2,
 \qquad M\ge N_{\mathrm z}.
\end{equation}
Enlarge the earlier $N_{\mathrm z}$ if necessary.

At $\tau=\log Q_M$ put $h_j=C_j\delta_jQ_M^{\gamma_j}$.
Let $e_M$ be the $K^{-1}$ distance of the actual and reference
squared-link logarithms at that time. Write $\mathfrak r_{\mathrm{ref}}$
for the vector of reference squared links divided componentwise by their
past asymptotic squared links. Internal core links are at least
two;~\eqref{eq:graded} and $|\log(1+z)|\le2|z|$ for $|z|\le1/2$ give
\begin{equation}\label{eq:reference-log-bound}
 \knorm{\log\mathfrak r_{\mathrm{ref}}}
       \le C_{\mathrm{ref}}\sum_jh_j^2.
\end{equation}
A rational upper bound for
$\sqrt{n-1}\max(2H_{\mathrm e},4C_{\mathrm e})/\sqrt\lambda$ suffices.
Thus, provided $M\ge N_{\mathrm z}$ and $\max h_j\le h_*$,
\begin{equation}\label{eq:full-entry}
 S_M+e_M\le A Q_M^{-\rho}
   +A Q_M^{k_{\mathrm p}}\sum_j\delta_j^2
   +C_{\mathrm{ref}}\sum_j C_j^2\delta_j^2Q_M^{2\gamma_j}.
\end{equation}
The common normalization by $4$ in~\eqref{eq:LV} cancels from the
logarithmic distance. No amplitude or time shift has been fitted.

\section{Uniform comparison over the whole future}\label{sec:comparison}

The remaining passage uses dimension-only estimates. Once relative entry
is achieved, the number of designated weak cuts no longer appears.

\subsection{A tube with integrable forcing}

Let $C_s$ bound the weighted remainder in~\eqref{eq:relative-map} on
$|x_i|\le B,S\le1$, and put $s_*=(8B^2)^{-1}$.
Choose an effective $Q_*$ so that the chart is valid, every
$I+L_\ell/Q$ has nonnegative diagonal, and
$C_s/\sqrt Q\le s_*/16$ for $Q\ge Q_*$.

\begin{lemma}[Transverse tube]\label{lem:tube}
If $Q_M\ge Q_*$ and $S_M\le s_*/2$, then for all $m\ge M$,
\begin{align}\label{eq:tube}
 S_m&\le(Q_M/Q_m)^{1/4}A_M,\qquad
 A_M=S_M+8C_sQ_M^{-1/2}\le s_*,\\
 \norm{H_m}&\le BS_m,\qquad
 \sum_{m\ge M}\Delta\tau_m\norm{H_m}^2\le3B^2A_M^2,\notag
\end{align}
where $H_m$ is the higher-diagonal part of $Z_m$ and
$\Delta\tau_m=\log(Q_{m+1}/Q_m)$.
\end{lemma}
\begin{proof}
The layer and nonlinear estimates in Lemma~\ref{lem:interfaces} give,
while $S_m\le s_*$,
\[
 S_{m+1}\le(1-5/(16Q_m))S_m+C_sQ_m^{-3/2}.
\]
Its increasing scalar majorant is below $s_*$ at the boundary. First exit
therefore keeps the tube invariant. Weaken $5/16$ to $1/4$ and use
$\prod_{j=k}^{m-1}(1-1/(4Q_j))\le(Q_k/Q_m)^{1/4}$.
For a source at $k$ the product begins at $k+1$;
$\sum_{q\ge Q}q^{-5/4}\le5Q^{-1/4}$ and $5\,2^{1/4}<8$ give the first
line of~\eqref{eq:tube}. Finally $|Z_{ij}|\le B|\sigma_{ij}|$,
$\Delta\tau_m\le Q_m^{-1}$ and
$\sum_{q\ge Q}q^{-3/2}\le3Q^{-1/2}$ give the second.
\end{proof}

\begin{proposition}[Direct all-time comparison]\label{prop:comparison}
After increasing $Q_*$ effectively, the hypotheses of
Lemma~\ref{lem:tube} imply, for all integers $m_0\ge M\ge1$,
\begin{equation}\label{eq:direct}
 \sup_{m\ge m_0}
 \norm{\sqrt m\,N_m-\Zref_{(C_j\delta_j)}(\log m)}
 \le C_D(e_M+S_M+Q_M^{-1/2}+1/m_0).
\end{equation}
$C_D$ depends only on the dimension and fixed local bounds.
\end{proposition}
\begin{proof}
For the actual matrix put $v_{m,i}=(Z_m)_{i,i+1}^2/4$, $u_m=\log v_m$,
and
\[
 b_{m,i}=\sum_{k<i-1}(Z_m)_{k,i}^2-\sum_{k>i+1}(Z_m)_{i,k}^2,\qquad
 \varphi_{m,i}=(b_{m,i}-b_{m,i+1})/8.
\]
Each higher-entry square contributes with opposite signs to two $b$
coordinates, so
\begin{equation}\label{eq:force}
 \knorm{\varphi_m}\le\norm{H_m}^2/(2\sqrt\lambda).
\end{equation}
The uniform positive-multiplier expansion~\eqref{eq:log-normal} gives
\begin{equation}\label{eq:log-step}
 u_{m+1}-u_m=\Delta\tau_m(\mathbf1-Kv_m+\varphi_m)+r_m,\qquad
 \knorm{r_m}\le C_RQ_m^{-3/2}.
\end{equation}
Replacing $1/Q_m$ by $\Delta\tau_m$ costs only $O(Q_m^{-2})$.

Interpolate $u$ linearly between $\tau_m=\log Q_m$. Endpoint exponentials
are bounded by $B^2/4$, so their interpolated values are too.
Since $\Delta\tau_m\ge1/(2Q_m)$,~\eqref{eq:log-step} bounds $u'$ without
an inverse small coordinate. The exponential derivative is bounded above
by $B^2/4$ along the interpolation. Hence almost everywhere
\begin{equation}\label{eq:log-interpolation}
 u'=\mathbf1-Ke^u+\varphi_m+e(\tau),\qquad
 \knorm{e(\tau)}\le C_{\log}Q_m^{-1/2}.
\end{equation}
For example, the rational bounds
$G_B=n^2+nB^2$, $G_1=G_B+2C_R$ and
$C_{\log}=2C_R+(B^2/2)G_1$ suffice. They use
$\lambda\ge n^{-2}$ and $\Lambda\le2$.

Let $w_i(\tau)=(\Zref_{(C_j\delta_j)}(\tau))_{i,i+1}^2/4$ and
$\xi=u-\log w$. Then
\begin{align}\label{eq:forced-log}
 \frac12(\xi^TK^{-1}\xi)'
 &=-\sum_i(u_i-\log w_i)(e^{u_i}-w_i)
                      +\ip{\xi}{\varphi_m+e}_{K^{-1}}\notag\\
 &\le\knorm{\xi}\knorm{\varphi_m+e}.
\end{align}
Regularizing the norm at zero and integrating, with~\eqref{eq:tube},
\eqref{eq:force} and~\eqref{eq:log-interpolation}, gives over the entire future
\begin{equation}\label{eq:future-log}
 \knorm{\xi(\tau)}
 \le e_M+\frac{3B^2A_M^2}{2\sqrt\lambda}
                        +3C_{\log}Q_M^{-1/2}.
\end{equation}
This is non-expansion with integrable forcing, not a positive contraction
rate. It introduces no factor proportional to a waiting interval.

At the knots, the derivative of $2e^{u_i/2}$ between the compared values
is at most $B/2$, and $\norm{\xi}_2\le\sqrt\Lambda\knorm{\xi}$.
Adding the higher entries bounds the matrix error by
\[
 BA_M+\frac{B\sqrt\Lambda}{2}
    \left(e_M+\frac{3B^2A_M^2}{2\sqrt\lambda}
                          +3C_{\log}Q_M^{-1/2}\right).
\]
Since $A_M\le1$, use $A_M^2\le A_M$. Replacing $\sqrt{m+1}$ by $\sqrt m$
and $\log(m+1)$ by $\log m$ costs at most $(B+V_B)/m_0$.
For instance, with $C_{\mathrm t}=B+3nB^3/2$, choose
\[
 C_D\ge\max(C_{\mathrm t},B,8C_sC_{\mathrm t}+3BC_{\log},B+V_B,1).
\]
This proves~\eqref{eq:direct}. No accumulated orthogonal conjugator or
long-time continuous-dependence constant enters the argument.
\end{proof}

\subsection{Choosing the growing prefix}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Construct all preceding constants before choosing a prefix. Put
\begin{align}\label{eq:assembly-data}
 J_{\mathrm p}&=\max(k_{\mathrm p},\lceil2\gamma_1\rceil,
                   \lceil2\gamma_2\rceil,\lceil2\gamma_3\rceil,1),\notag\\
 \chi&=(J_{\mathrm p}+1)^{-1},\qquad \eta=\rho\chi,\notag\\
 H_{\mathrm p}&=3\,2^{k_{\mathrm p}}A,
 &H_{\mathrm r}&=C_{\mathrm{ref}}\sum_j2^{\lceil2\gamma_j\rceil}C_j^2,\notag\\
 H_{\mathrm h}&=2^{\lceil\max_j\gamma_j\rceil}.
\end{align}
Let $H_{\mathrm{tot}}=A+H_{\mathrm p}+H_{\mathrm r}$ and
$N_{\mathrm{ent}}=\max(1,N_{\mathrm z},Q_*)$.
Choose an integer $m_*\ge N_{\mathrm{ent}}$ with
$A(m_*+1)^{-\rho}\le s_*/8$.
Choose a positive dyadic $\mu_*$ no larger than
\begin{equation}\label{eq:thresholds}
 \frac12,\quad
 (N_{\mathrm{ent}}+1)^{-1/\chi},\quad
 (h_*/H_{\mathrm h})^2,\quad
 [s_*/(8H_{\mathrm{tot}})]^{1/\eta}.
\end{equation}
Only now, for $\mu\le\mu_*$ and $m_0\ge m_*$, set
$M=\min(m_0,\lfloor\mu^{-\chi}\rfloor)$ and $Q=M+1$.
Both branches of this minimum satisfy
\begin{equation}\label{eq:floor}
 M\ge N_{\mathrm{ent}},\qquad
 \min(m_0+1,\mu^{-\chi})\le Q\le2\mu^{-\chi},\qquad
 Q^{-\rho}\le(m_0+1)^{-\rho}+\mu^\eta.
\end{equation}
Because $\sum_j\delta_j^2\le3\mu^2$ and
$2-\chi J_{\mathrm p}>1$,
\begin{align}\label{eq:small-terms}
 A Q^{k_{\mathrm p}}\sum_j\delta_j^2&\le H_{\mathrm p}\mu,\notag\\
 C_{\mathrm{ref}}\sum_jC_j^2\delta_j^2Q^{2\gamma_j}
                              &\le H_{\mathrm r}\mu,\\
 \max_jC_j\delta_jQ^{\gamma_j}&\le H_{\mathrm h}\mu^{1/2}\le h_*.\notag
\end{align}
Here $C_j\le1$, and $C_j^2$ is rational. Since $\eta<1$,
\eqref{eq:full-entry} gives
\[
 S_M+e_M\le A(m_0+1)^{-\rho}+H_{\mathrm{tot}}\mu^\eta\le s_*/4.
\]
The time and small-parameter thresholds bound its two terms by $s_*/8$.
All hypotheses of Proposition~\ref{prop:comparison} hold.
Finally $Q^{-1/2}\le Q^{-\rho}$ and
$1/m_0\le2(m_0+1)^{-\rho}$, so~\eqref{eq:direct} proves~\eqref{eq:main},
for example with $C\ge C_D(A+3+H_{\mathrm p}+H_{\mathrm r})$.
The constants were chosen independently of individual links, their ratios
and the relative sizes of $m_0$ and $\mu^{-\chi}$.
\end{proof}

\section{Calibrated merger hierarchies}\label{sec:hierarchy}

In this section $\delta_j=a_j\varepsilon^{\alpha_j}$, with all
$a_j,\alpha_j>0$ fixed and $L=\log(1/\varepsilon)$.
Only the four original blocks and their contiguous proper subsystems are
used. Write $Y^{u,v}_A$ for the one-link positive reference with past core
$W_u\oplus W_v$ and entrance $Ae^{(u+v)\tau/4}$.

\subsection{An exact product at any original cut}

Choose $c\in\{c_1,c_2,c_3\}$, put $u=c,v=n-c$, and define tent weights
\[
 \vartheta_i^{(c)}=
 \begin{cases}i/u,&i\le c,\\(n-i)/v,&i\ge c.\end{cases}
 \qquad
 \mathcal P_c(x)=\prod_{i=1}^{n-1}x_i^{\vartheta_i^{(c)}}.
\]
The two definitions agree at $c$, where the weight is one.
Set
\begin{equation}\label{eq:root-data}
 q_c=\sum_{j=1}^3\vartheta_{c_j}^{(c)}\alpha_j,\qquad
 \kappa_c=\frac{4q_c}{n},\qquad
 a_c^{\mathrm{eff}}=\prod_{j=1}^3a_j^{\vartheta_{c_j}^{(c)}}.
\end{equation}

\begin{lemma}[Product and constant cancellation]\label{lem:root-product}
For the reference $\Zref_{(C_j\delta_j)}$,
\begin{equation}\label{eq:root-product}
 \mathcal P_c(x(\tau))
 =a_c^{\mathrm{eff}}e^{n(\tau-\kappa_cL)/4}
   \exp\left[-\frac{n}{16uv}
           \int_{-\infty}^{\tau}x_c(t)^2\,\dd t\right].
\end{equation}
\end{lemma}
\begin{proof}
With endpoint weights zero, $K\vartheta^{(c)}=n e_c/(2uv)$ and
$\sum_i\vartheta_i^{(c)}=n/2$. Equation~\eqref{eq:LV} therefore gives
\begin{equation}\label{eq:product-drift}
 (\log\mathcal P_c)'=\frac n4-\frac{n x_c^2}{16uv}.
\end{equation}
This is the weighted-product device of
\cite[Lemma 4.1 and Corollary 6.2]{Separated}, here restricted to the
positive bidiagonal reference.

To identify its past constant, put $F(k)=2^{k-1}(k-1)!$, $F(1)=1$,
and $c_0=0,c_4=n$. The weights are affine inside each original block.
Symmetry of the core links gives the internal core product
\[
 B_4=\prod_{i=1}^4
 F(k_i)^{(\vartheta_{c_{i-1}}^{(c)}+\vartheta_{c_i}^{(c)})/2}.
\]
Since $C_j=(F(k_j)F(k_{j+1}))^{-1/2}$, every exponent cancels in
$B_4\prod_jC_j^{\vartheta_{c_j}^{(c)}}=1$.
Trapezoidal summation of the same affine weights gives
$\sum_j\vartheta_{c_j}^{(c)}\gamma_j=n/4$.
Thus the past product constant is
$a_c^{\mathrm{eff}}e^{-q_cL}$.
The cut entrance makes the past integral finite, and integration of
\eqref{eq:product-drift} proves~\eqref{eq:root-product}.
The same calculation with omitted factors applies to proper subsystems.
Empty singleton products cause no exception.
\end{proof}

\subsection{Matching a final cut}

Deleting $c$ gives two independent component references. Say that a
component has completion clock $\kappa^{\mathrm{end}}$ if at time
$\kappa_{\mathrm{test}}L$ its links tend to the full component core for every
$\kappa_{\mathrm{test}}>\kappa^{\mathrm{end}}$. Lemma~\ref{lem:completion} below gives
these clocks for every proper component needed here.

\begin{theorem}[Final-cut matching]\label{thm:matching}
Suppose the two component clocks satisfy
\begin{equation}\label{eq:final-gap}
 \kappa_c>\max(\kappa_{\mathrm L}^{\mathrm{end}},
              \kappa_{\mathrm R}^{\mathrm{end}}).
\end{equation}
Then, locally uniformly for real $\theta$,
\begin{equation}\label{eq:matching}
 \Zref_{(C_j\delta_j)}(\kappa_cL+\theta)
       \longrightarrow Y^{u,v}_{\calC uv\,a_c^{\mathrm{eff}}}(\theta).
\end{equation}
The same limit holds for $\sqrt{m_L(\theta)}N_{m_L(\theta)}$ with
$m_L(\theta)=\lfloor e^{\kappa_cL+\theta}\rfloor$.
\end{theorem}
\begin{proof}
Choose $\kappa_{\mathrm{mid}}$ strictly between the two sides of~\eqref{eq:final-gap}.
By cooperative comparison, at time $\kappa_{\mathrm{mid}}L$ every non-$c$ link of the
full reference is bounded below by the corresponding isolated component
link. These tend to positive full-core links. Monotonicity preserves a
uniform positive lower bound afterwards.
Discard the nonnegative defect in~\eqref{eq:root-product} and divide by
the non-$c$ factors. For a fixed constant $C_{\mathrm{cut}}$ and large $L$,
\begin{align}\label{eq:cut-upper}
 x_c(\kappa_{\mathrm{mid}}L)&\le C_{\mathrm{cut}}e^{-n(\kappa_c-\kappa_{\mathrm{mid}})L/4},\notag\\
 x_c(\tau)&\le C_{\mathrm{cut}}e^{n(\tau-\kappa_cL)/4},
                                      \qquad \tau\ge\kappa_{\mathrm{mid}}L.
\end{align}

The entire earlier interval can be controlled without multiplying by its
length. For large $L$, $x_c(\kappa_{\mathrm{mid}}L)^2\le2$, and monotonicity gives this
bound at every earlier time. The first-link equation implies
\[
 (\log x_c)'=\frac12-\frac{x_c^2}{8}
                   +\frac{x_{c-1}^2+x_{c+1}^2}{16}\ge\frac14.
\]
Consequently $\int_{-\infty}^{\kappa_{\mathrm{mid}}L}x_c^2\le2x_c(\kappa_{\mathrm{mid}}L)^2$.
Integrating the second bound in~\eqref{eq:cut-upper} afterwards gives,
for each fixed $S>0$,
\begin{equation}\label{eq:cut-integral}
 \limsup_{L\to\infty}
 \int_{-\infty}^{\kappa_cL-S}x_c^2
              \le C'_{\mathrm{cut}}e^{-nS/2}.
\end{equation}
This is a fixed-strict-gap matching argument. Its large-$L$ threshold need
not be uniform as the final gap closes.

It remains to control the component shapes. Let $v,w$ be the normalized
squared links of the left component in the full and isolated references,
and $\xi_{\mathrm L}=\log v-\log w$. The only external forcing is
\[
 \xi_{\mathrm L}'=-K_u(v-w)+(x_c^2/8)e_{u-1}.
\]
The forced log identity used in~\eqref{eq:forced-log}, now with zero past
log difference, gives
\begin{equation}\label{eq:component-log}
 \norm{\xi_{\mathrm L}(T)}_{K_u^{-1}}
 \le\frac{\norm{e_{u-1}}_{K_u^{-1}}}{8}
                    \int_{-\infty}^T x_c^2.
\end{equation}
The right component has forcing at its first coordinate. A component of
total size one has no coordinate and its comparison is omitted.
At $T=\kappa_cL-S$, the isolated components tend to their full cores,
while~\eqref{eq:cut-integral} bounds the full/isolated shape difference by
$O(e^{-nS/2})$ after $L\to\infty$.

Shift time by $\kappa_cL$. The invariant full box and bounded derivatives
give subsequential compactness on every finite interval.
The same integral estimate is finite at each fixed shifted time, so
\eqref{eq:root-product} gives a positive lower bound for the product there.
Other factors are bounded above, hence the limiting cut is positive.
The component links are positive as well. As $\theta\to-\infty$,
\eqref{eq:component-log} supplies the two component cores, and the
product defect tends to one. Their internal weighted product is
$(F(u)F(v))^{1/2}=\calC uv^{-1}$.
Therefore the limiting cut entrance is
$\calC uv\,a_c^{\mathrm{eff}}e^{n\theta/4}$.
Limit-only uniqueness from Lemma~\ref{lem:reference} identifies every
subsequential limit, proving~\eqref{eq:matching}.
The limits are taken in the order $L\to\infty$ at fixed $S$, then $S\to\infty$.

Before $\kappa_{\mathrm{mid}}L$, the whole integral in~\eqref{eq:component-log} tends
to zero, and $x_c$ itself tends to zero. Thus every earlier compact
component profile also transfers to the full reference.
Finally, on a compact $\theta$ interval, $\min m_L(\theta)\to\infty$
and $\mu\to0$. Theorem~\ref{thm:main} and the uniform speed bound
\eqref{eq:ref-speed} handle the rounded logarithmic times and prove the
discrete conclusion.
\end{proof}

\begin{lemma}[Proper-component clocks]\label{lem:completion}
A component with one original block is stationary and may use clock zero.
Two sizes $a,b$ with power $\alpha$ have completion clock $4\alpha/(a+b)$.
Three sizes $a,b,c$ with powers $\alpha,\beta$ have completion clock
\begin{equation}\label{eq:three-completion}
 \frac4{a+b+c}
 \max\left(\alpha+\frac{c\beta}{b+c},
                 \frac{a\alpha}{a+b}+\beta\right).
\end{equation}
\end{lemma}
\begin{proof}
For two blocks, exact time translation fixes the entrance amplitude, and
Lemma~\ref{lem:order} gives the later full core.
For three, compare $t_1=4\alpha/(a+b)$ and $t_2=4\beta/(b+c)$.
If they agree, common-clock translation gives a fixed positive
two-entrance reference, which tends to its full core.
If $t_1<t_2$, the second cut is final, with clock
$4[\beta+a\alpha/(a+b)]/(a+b+c)>t_1$.
Apply the conditional matching proof above to the two-block left component
and stationary right block. Its later one-link profile approaches the
full core. For any tolerance, first choose a sufficiently late fixed
time in that profile, then take $L$ large; monotonicity and the full-box
upper bound give completion at every larger clock.
The opposite ordering is symmetric.
The difference of the two expressions inside the maximum has the sign
of $t_2-t_1$, proving~\eqref{eq:three-completion}.
This argument uses only two-block completion to prove three-block
completion, so it assumes no four-block matching conclusion.
\end{proof}

\subsection{Two disjoint early pairs}\label{subsec:two-pairs}

\begin{corollary}\label{cor:two-pairs}
Let $u=p+q,v=r+s$ and
$(\delta_1,\delta_2,\delta_3)=(a\varepsilon^\alpha,
b\varepsilon^\beta,c\varepsilon^\zeta)$. Put
\[
 \kappa_{\mathrm L}=\frac{4\alpha}{u},\quad
 \kappa_{\mathrm R}=\frac{4\zeta}{v},\quad
 \kappa_{\mathrm T}=\frac4n
       \left(\beta+\frac pu\alpha+\frac sv\zeta\right).
\]
If $\kappa_{\mathrm T}>\max(\kappa_{\mathrm L},\kappa_{\mathrm R})$,
the last reference and discrete profiles are the one-link reference
for sizes $u,v$ with entrance
\begin{equation}\label{eq:two-pair-amplitude}
 \calC uv\,a^{p/u}bc^{s/v}.
\end{equation}
Equal outer clocks are allowed. The two early pair profiles transfer
on their separate or common compact windows.
\end{corollary}
\begin{proof}
Use the middle cut in Theorem~\ref{thm:matching};
its two other cut weights are $p/u$ and $s/v$.
The component clocks are the two one-link clocks.
\end{proof}

\subsection{The six strict orders}

For current contiguous masses $A,B$ and joining exponent $b$, assign
clock $4b/(A+B)$. Merge an edge with smallest clock and update its left
neighboring exponent by $Bb/(A+B)$ and its right one by $Ab/(A+B)$.
Remove that edge and replace $A,B$ by $A+B$.
Positive coefficients update multiplicatively by the same powers.
More explicitly, write the current masses, exponents and coefficients
before event $t$ as $(M_1,\ldots,M_{5-t})$,
$(b_1,\ldots,b_{4-t})$ and $(d_1,\ldots,d_{4-t})$.
Initially these are $(p,q,r,s)$, $(\alpha_1,\alpha_2,\alpha_3)$ and
$(a_1,a_2,a_3)$. If edge $e$ joins masses $A=M_e,B=M_{e+1}$,
its clock and entrance amplitude are
\[
 \kappa_t=\frac{4b_e}{A+B},\qquad
 \mathfrak a_t=C_{A,B}d_e.
\]
When edge $e$ is removed, multiply an existing left-neighbor coefficient
by $d_e^{B/(A+B)}$ and an existing right-neighbor coefficient by
$d_e^{A/(A+B)}$, alongside the exponent updates above.
At this point the recursion is an algebraic description; the following
argument justifies its dynamical interpretation under strict ordering.

\begin{proposition}[Last clock of the recursion]\label{prop:clock}
For four blocks the last clock is $(4/n)\max(q_{c_1},q_{c_2},q_{c_3})$.
The last edge attains that maximum.
\end{proposition}
\begin{proof}
For a surviving cut $c_j$, its tent-weighted exponent sum $q_{c_j}$
is unchanged when another cut is eliminated: the removed tent value is
the mass-weighted average of its two neighboring values.
Write $R_j=c_j(n-c_j)/n$ and $\mathfrak h_j=R_jq_{c_j}$. At a current edge
with adjacent masses $A,B$ and exponent $b_j$,
\[
 \mathfrak h_j=\frac{B\mathfrak h_{\mathrm{left}}+A\mathfrak h_{\mathrm{right}}}{A+B}
                            +\frac{b_jAB}{A+B},\qquad
 R_j=\frac{BR_{\mathrm{left}}+AR_{\mathrm{right}}}{A+B}
                            +\frac{AB}{n}.
\]
The first identity is the discrete Green-function identity for the tent
weights; the second follows from the quadratic $c(n-c)/n$.
Thus $q_{c_j}$ is a convex combination of neighboring $q$ values and
$n/4$ times its own current clock.
Every $q$ is itself $n/4$ times a positive weighted average of current
clocks, since $\sum_j\vartheta_{c_j}^{(c)}(A_j+B_j)=n$.
If a minimum-clock edge attains the maximum $q$, the convex combination
forces another maximum to remain, unless it is already the last edge.
Consequently elimination preserves the maximum. At the last edge
$q$ equals its current exponent, proving the assertion.
\end{proof}

\begin{corollary}[Strict calibrated hierarchies]\label{cor:strict}
For fixed positive data whose recursion has a unique smallest clock at
every stage, define, for event $t=1,2,3$, the $n$-dimensional block profile
\[
 \mathcal W_t(\theta)=
 \bigoplus_{\ell<e}W_{M_\ell}\ \oplus\
 Y^{A,B}_{\mathfrak a_t}(\theta)\ \oplus\
 \bigoplus_{\ell>e+1}W_{M_\ell},
\]
using the current masses and selected edge immediately before that event.
Empty direct sums are omitted. Put
$m_{t,L}(\theta)=\lfloor\exp(\kappa_tL+\theta)\rfloor$.
For every fixed $T>0$ and each event,
\begin{align}\label{eq:all-event-profiles}
 \sup_{|\theta|\le T}
 \norm{\mathcal Z_{(C_j\delta_j)}(\kappa_tL+\theta)
                   -\mathcal W_t(\theta)}&\longrightarrow0,\notag\\
 \sup_{|\theta|\le T}
 \norm{\sqrt{m_{t,L}(\theta)}N_{m_{t,L}(\theta)}
                   -\mathcal W_t(\theta)}&\longrightarrow0
 \qquad(L\to\infty).
\end{align}
The six orders and five binary trees are
\[
\begin{array}{c|c}
 \text{cut order}&\text{tree}\\ \hline
 123&(((12)3)4)\\
 213&((1(23))4)\\
 132,\ 312&((12)(34))\\
 231&(1((23)4))\\
 321&(1(2(34)))
\end{array}
\]
The final cut $c$ has entrance $\calC c{n-c}\,a_c^{\mathrm{eff}}$.
\end{corollary}
\begin{proof}
New clocks cannot decrease. For a neighboring edge, the old clock bound
and the update imply that its new exponent is at least the old minimum
clock times its new adjacent total mass divided by four. If the old
minimum is unique, all remaining clocks are strictly larger.
Before its final edge is removed, each of the two components follows its
own recursion; interleaving events on the other side changes only the
final edge's exponent. Its internal completion clock is therefore the
one in Lemma~\ref{lem:completion}.
The final strict clock is larger than both, so Theorem~\ref{thm:matching}
identifies the last profile and transfers the earlier component profiles.
Coefficient transport is the same linear identity applied to $\log a_j$;
the product formula supplies its exact calibration.
For an earlier event inside either final component, apply the same
argument to that proper component. On its compact event window the
final cut's integrated forcing tends to zero, as proved in
Theorem~\ref{thm:matching}; its component profile therefore transfers.
The other current components are between their strict clocks and tend
to their full cores. This gives the displayed direct sums for all events.
Theorem~\ref{thm:main} and the speed bound handle discrete rounding.
This proves all listed strict orders. The two-pair corollary also covers
commuting early events with equal clocks.
\end{proof}

For reference, the three linear forms are
\begin{align*}
 q_{c_1}&=\alpha_1+\frac{r+s}{q+r+s}\alpha_2
                         +\frac{s}{q+r+s}\alpha_3,\\
 q_{c_2}&=\frac{p}{p+q}\alpha_1+\alpha_2+\frac{s}{r+s}\alpha_3,\\
 q_{c_3}&=\frac{p}{p+q+r}\alpha_1
                     +\frac{p+q}{p+q+r}\alpha_2+\alpha_3.
\end{align*}
At final ties we assert the joint-reference comparison, not a binary tree
chosen by a tie-break or a complete separate classification of tied
coarsening profiles. The fixed-strict-data matching theorem must not be
relabeled uniform as its final gap tends to zero.
Theorem~\ref{thm:matching} itself only needs the strict final gap; ties
inside a proper component are already allowed by
Lemma~\ref{lem:completion}. The additional strict-order hypothesis above
separates every event so that~\eqref{eq:all-event-profiles} specifies them
individually.

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\subsection{Scope and further directions}

The results concern four fixed Jordan sizes, three positive real joining
entries and the ordinary half transform in the stated moving gauge.
The joint comparison is uniform in the weak entries and over the entire
future after a separately chosen lower observation time.
The separated-profile conclusions use fixed power data and a strict final
gap. They are not uniform separated profiles at a closing final gap;
the joint reference supplies the comparison there.
Complex phases, generic upper perturbations, varying dimension, an arbitrary
number of blocks, endpoint rates and optimal power exponents are outside
the claims. A complete separate taxonomy of tied coarsening profiles is
also not asserted. Practical certified constants and such tied-profile
descriptions are possible further questions.

\subsection{Research standard, status and verification}

The author's own published AI Assisted Mathematical Research Public Release
Standard (AIM-R), version 2.6, editorial edition 2 \cite{AIMR}, governs the
assurance record. It is a research and verification protocol, not external
accreditation or certification. All principal claims retain provisional
candidate status. The conventional argument is given here; finite exact
and floating diagnostics support selected formulas and examples but are
not premises proving the general theorem.
The matching Research Assurance Record, claim map and detailed verification
scope are in the accompanying support.

Claude's substantive adversarial review of the precursor manuscript found
no mathematical defect in its examined scope. Fresh-context reconstruction
and a proof-aware readback closed the required exposition findings.
The reviewed mathematical argument carries into this version with editorial
identity and source-context updates. The report identifies the exact reviewed
editions, reading-order deviation and retained trust limits.
No human mathematical examination or formal verification of the general
claims is recorded. The authoring correction pass used the concise
organization guide \cite{WritingGuide}; it is not an independent recheck.
File hashes, reproducibility and AI agreement do not supply the missing
verification needed for established status.

\subsection{AI assistance and actual human assessment}

OpenAI Codex supplied substantive assistance with derivation, proof
development, code, literature assessment and exposition.
Robert Barritz selected the direction, fixed the scope and authorized the
bounded work. Those leadership decisions do not constitute mathematical
examination. Reviews of earlier companion editions retain their actual
scopes and are not reviews of this new four-block argument.
Claude (Anthropic) provided adversarial AI review and readability examination
of the precursor manuscript, with a focused readback of the repaired passages.

\subsection{Tools and computational resources}

\paragraph{Tool and Computational Resource Disclosure.}
Python standard-library rational arithmetic was used for finite algebraic
diagnostics, and NumPy floating arithmetic for matrix and reference-flow
experiments. These are supporting checks, not rigorous interval
certificates or an exhaustive universal verification. The proof uses
ordinary analytic matrix calculus, finite-dimensional ODE theory and
effective real quantifier elimination as a classical constructibility
premise. No general certified constant generator or theorem prover was run.
LaTeX produces the reading PDF. The proof and archived checks can be
inspected without an external AI service; the report gives dependencies,
commands and measured local resource scopes.

\subsection{Reproducibility and supporting material}

The paper is identified as Preprint Version 1, dated 2 November 2026.
Its accompanying archive is
\begin{center}\small\suppname\end{center}
The archive contains the exact reading PDF, editable sources,
\nolinkurl{report/VERIFICATION_AND_REPRODUCIBILITY_REPORT.md},
the claim and assurance records, finite diagnostic code and data, and
an entry-point \nolinkurl{README.md}. It distinguishes reading the proof,
checking file identities, replaying finite examples and rebuilding the
PDF. A manifest check establishes identity, not mathematical truth.

\subsection{Reuse and declarations}

Original text, code and diagnostic data are dedicated under CC0 1.0
Universal. Cited works and third-party dependencies retain their
applicable rights. Source and license notices are retained in the support.

\subsection{Corrections}

Robert Barritz is responsible for handling reports through
\url{https://tally.so/r/XxVr7O}.
Reports should identify the edition and affected statement or passage.
Released editions will be preserved and substantive corrections linked to
the affected version, following the cited protocol's response process.

\appendix
\section{Dimension-only matrix interfaces}\label{app:interfaces}

These are the dimension-dependent forms used in
\cite[Lemmas 3.1--3.4]{Quantitative}. We give their arguments to specify
the hypotheses and the extension to the four-block disconnected background.
No general matrix discrete/continuous shadowing theorem is imported.

\begin{lemma}\label{lem:interfaces}
The following facts hold for the family~\eqref{eq:initial}, including its
signed cube when that cube is used as an analytic auxiliary family.
\begin{enumerate}
\item With $E_m=\norm{N_m}^2$, effective constants satisfy
\begin{equation}\label{eq:energy}
 E_m\le C_E/Q_m,\qquad
 \sum_{m\ge M}E_m^{3/2}\le2\sqrt{E_M}/\kappa_E.
\end{equation}
One may take
$d_n^2=n(n^2-1)/12$,
$\kappa_E=[8d_n^2(2n-1)]^{-1}$ and
$C_E=\max(n-1,\kappa_E^{-1})$.
Fix an integer $B$ with
$B^2\ge\max(C_E,2n(n^2-1)/3)$.
\item The exact first-link multiplier is
\begin{equation}\label{eq:multiplier}
 (\T(N))_{i,i+1}=N_{i,i+1}R_{ii}/R_{i+1,i+1}.
\end{equation}
On a fixed norm ball the rescaled map has analytic local form
\begin{equation}\label{eq:normal-form}
 M_t(Z)=Z+t^2\G(Z)+t^3\mathcal R(t,Z),
\end{equation}
with bounded derivatives of every fixed finite required order. Its uniform
logarithmic first-link form is
\begin{equation}\label{eq:log-normal}
 2\log\frac{(M_t(Z))_{i,i+1}}{Z_{i,i+1}}
 =t^2\left[1+\frac{\CC_{ii}(Z)-\CC_{i+1,i+1}(Z)}8\right]+O(t^3).
\end{equation}
At zero first links, the quotient means its positive multiplier.
\item The exact path-ratio map extends jointly analytically through any
collection of zero first links and has the form
\begin{equation}\label{eq:relative-map}
 \sigma^+=\sigma+t^2\mathcal H(x,\sigma)+t^3\mathcal E(t,x,\sigma)
\end{equation}
on $|x_i|\le B$, $|r_{ij}|\le1$, for sufficiently small fixed $|t|$.
For the cubic field, its unweighted equation is
\begin{align}\label{eq:ratio-field}
 \overline c_{ik}
 &=\sum_{\ell<i}r_{\ell i}r_{\ell k}\Pi_{\ell i}^2
           -\sum_{\ell>k}r_{i\ell}r_{k\ell}\Pi_{k\ell}^2,\notag\\
 r_{ij}'&=-\frac{j-i-1}{2}r_{ij}
   +\frac18\sum_{i<k<j}
       (\overline c_{ik}r_{kj}-r_{ik}\overline c_{kj}).
\end{align}
The linear operator at distance $\ell=j-i\ge2$ is
\begin{equation}\label{eq:layer}
 (L_\ell r)_{ij}=-\frac{\ell-1}{2}r_{ij}
 +\frac{x_{i-1}^2r_{i-1,j-1}+x_j^2r_{i+1,j+1}
                     -(x_i^2+x_{j-1}^2)r_{ij}}8,
\end{equation}
with absent boundary terms omitted. It is Metzler, with column sums at
most $-(\ell-1)/2$. The nonlinear weighted part satisfies
\begin{equation}\label{eq:nonlinear}
 \norm{\mathcal H-L\sigma}_1\le B^2S^2+(B^2/2)S^3.
\end{equation}
\item For the disconnected initial matrix
$J_p\oplus J_q\oplus J_r\oplus J_s$, the rescaled internal first links
and weighted internal ratios converge to their core values. For every
rational $0<b<1/2$, their distance is at most $A_0Q_m^{-b}$
beyond an effective index.
\end{enumerate}
\end{lemma}

\begin{proof}[Energy]
Write $I+N=UP_N$, $P_N=|I+N|$. Polar multiplication gives
$E-E^+=\norm{P_N-U^TP_NU}^2/2$.
The Sylvester identity for the difference of squares yields
\[
 \frac{\norm{\CC(N)}^2}{8\norm{P_N}_{\mathrm{op}}^2}
 \le E-E^+
 \le\frac{\norm{\CC(N)}^2}{8\lambda_{\min}(P_N)^2}.
\]
For $D_n=\diag(1,\ldots,n)-(n+1)I/2$,
$\tr(D_n\CC(N))=\sum_{i<j}(j-i)|N_{ij}|^2\ge E$ and
$\norm{D_n}=d_n$.
On the initial energy ball,
\[
 \norm{P_N}_{\mathrm{op}}^2
 =\lambda_{\max}((I+N)^T(I+N))
 \le\tr((I+N)^T(I+N))=n+E\le2n-1.
\]
Thus $E-E^+\ge\kappa_EE^2$. Reciprocal-energy telescoping gives the
first bound in~\eqref{eq:energy}. Also
$\sqrt E-\sqrt{E^+}\ge\kappa_EE^{3/2}/2$ gives its tail bound.
The signed four-block family has initial energy
$n-4+\sum_j\delta_j^2\le n-1$.
\end{proof}

\begin{proof}[Local forms and ratios]
Let $h_t=(I+tZ)^{1/2}$ be the finite upper binomial polynomial,
$B_t=R(tZ)h_t^{-1}$ and $Y_t=B_t^TB_t$.
Their defining equations give
\[
 Y_t(h_th_t^T)Y_t=h_t^Th_t,\qquad
 h_t^Th_t-h_th_t^T=t^2\CC(Z)/4+O(t^3).
\]
Thus $Y_t=I+t^2\CC(Z)/8+O(t^3)$ and
$B_t=I+t^2\up\CC(Z)/8+O(t^3)$.
The factor $h_t$ commutes with $Z$, proving~\eqref{eq:normal-form}.
Upper triangular multiplication proves~\eqref{eq:multiplier} and then
\eqref{eq:log-normal}. These arguments bound the multiplier itself,
not an additive error divided by a small first link.

If $x_k=0$, the parametrized matrix has a zero whole cut.
Root and positive-diagonal Cholesky preserve its contiguous block
decomposition. Each output crossing $k$ vanishes. Successive analytic
division gives its complete path factor $\Pi_{ij}$, including at
intersections of zero planes; after one division, vanishing on another
follows by continuity from its dense nonzero part.
The denominator of the ratio update is the product of positive analytic
first-link multipliers, with value one at $t=0$.
This proves the joint extension and~\eqref{eq:relative-map}.
For example $|t|\le(16nB^{n-1})^{-1}$ gives a fixed nonsingularity
margin on the stated box; shrink effectively if necessary.

Multiplication of $\CC(Z)$ divided by a path gives
$\overline c_{ik}$ in~\eqref{eq:ratio-field}.
Differentiating the path ratio cancels the diagonal commutator terms by
telescoping and gives the second identity.
Its linear terms are~\eqref{eq:layer}. A source sends gains
$x_i^2/8$ and $x_{j-1}^2/8$ to its two available neighboring intervals.
They cancel at most the two losses in its column; missing recipients
only decrease its sum. Distance weights do not change this linear operator.

For the nonlinear count, the four ordered structural types are
\[
 (r_{\ell i},r_{\ell k},r_{kj}),\
 (r_{i\ell},r_{k\ell},r_{kj}),\
 (r_{ik},r_{\ell k},r_{\ell j}),\
 (r_{ik},r_{k\ell},r_{j\ell}).
\]
Their index conditions are respectively $\ell<i<k<j$;
$i<k<j,\ell>k$; $i<k<j,\ell<k$; and $i<k<j<\ell$.
The necessarily nonadjacent intervals in the four types are, respectively,
$[\ell,k)$, $[i,\ell)$, $[\ell,j)$ and $[k,\ell)$.
Only the other two intervals can be adjacent; when both are adjacent the
term belongs to the linear layer. If exactly one is adjacent, it is one
of two choices in each type. The remaining two intervals determine all
indices: for the first type, adjacency gives either $i=\ell+1$ or
$j=k+1$; for the second, either $\ell=k+1$ or $j=k+1$;
for the third, either $i=k-1$ or $\ell=k-1$; and for the fourth,
either $i=k-1$ or $\ell=j+1$.
Each choice therefore sums over a subset of the ordered pairs of higher
intervals, and its absolute sum is at most $S^2$.
There are at most eight such sums before the factor $1/8$.
If all three are nonadjacent, each type sums over a subset of ordered
triples of higher intervals, bounded by $S^3$, giving at most four sums.
For the first type its weighted coefficient is
$B^{2-2(i-\ell)}\Pi_{\ell i}^2\le B^2$; the other types have the same bound.
This proves~\eqref{eq:nonlinear} without a hidden dimension factor.
\end{proof}

\begin{proof}[Disconnected convergence and its effective rate]
It suffices to treat one block $J_k$, $k\ge2$.
Put $d_i=i(k-i)$, $S_k=\sum_i d_i=k(k^2-1)/6$ and
$H_k=\diag(k-1,k-3,\ldots,1-k)$.
For $E=\norm N^2$, the positive, scale-invariant product
\[
 h(N)=\frac{\prod_iN_{i,i+1}^{2d_i}}{E^{S_k}}
\]
is at most one. With $A=N/\sqrt E$, its logarithmic increment is
\[
 E\,g(A)+O(E^{3/2}),\qquad
 g(A)=\frac{S_k\norm{\CC(A)}^2-2B_{\mathrm w}(A)}8\ge0,\qquad
 B_{\mathrm w}(A)=\sum_{i<j}(j-i)|A_{ij}|^2.
\]
Indeed $\log R_{ii}=\CC_{ii}(N)/16+O(\norm N^3)$,
$E^+-E=-\norm{\CC(N)}^2/8+O(\norm N^5)$, and
$\tr(H_k\CC(N))=-2B_{\mathrm w}(N)$.
Cauchy--Schwarz, $\norm{H_k}^2=2S_k$ and $B_{\mathrm w}(A)\ge1$
give the sign. The summable tail in~\eqref{eq:energy} implies
$\sum_mE_mg(A_m)<\infty$.

On the fixed energy ball the inverse polynomial for $I+N$ bounds its
least singular value away from zero. The upper decrement estimate
therefore gives $E-E^+\le C E^2$. At large indices,
$E^+\ge E/2$ and reciprocal increments are bounded above.
Thus a nonzero block has $E_m$ bounded below as well as above by a
positive multiple of $Q_m^{-1}$, and $\sum E_m=\infty$.
The local form gives $\norm{A_{m+1}-A_m}\le C E_m$.
Since $g$ is Lipschitz on the unit sphere, a fixed positive value of $g$
would persist for a fixed positive accumulated energy. Disjoint such
intervals contradict the finite sum; hence $g(A_m)\to0$.

Equality forces $B_{\mathrm w}(A)=1$ and
$\CC(A)=-H_k/S_k$, which remove higher entries and fix the positive
first links to those of $W_k/\sqrt{4S_k}$.
This is the only accumulation point. Moreover,
\[
 E_{m+1}^{-1}-E_m^{-1}
       =\norm{\CC(A_m)}^2/8+O(\sqrt{E_m})\longrightarrow1/(4S_k).
\]
Cesaro averaging gives $Q_mE_m\to4S_k$, hence $Z_m\to W_k$.

For a local rate, $D=\diag(d_i)$ gives the first-link Jacobian
$J=-D^{1/2}K_kD^{1/2}$, with
\begin{equation}\label{eq:ground-state}
 z^T(-J-I)z=\frac12\sum_i d_id_{i+1}
 \left(\frac{z_i}{\sqrt{d_i}}-\frac{z_{i+1}}{\sqrt{d_{i+1}}}\right)^2
 \ge0.
\end{equation}
There is no linear first/higher coupling: higher entries affect first
links through squares, and $\G$ preserves bidiagonal matrices.
The remaining layers contract at rate at least $1/2$.
Write $x_m$ for the first links, $w$ for those of $W_k$, and define the
hybrid distance explicitly by
\[
 \mathfrak e_m=\norm{x_m-w}_2+\sum_{j-i\ge2}|\sigma_{ij,m}|.
\]
The Jacobian estimate and the layer bounds give, in a fixed neighborhood,
\[
 \mathfrak e_{m+1}\le(1-1/(2Q_m))\mathfrak e_m+
       C_{\mathrm{bg}}\mathfrak e_m^2/Q_m+
       C_{\mathrm{bg}}Q_m^{-3/2}.
\]
Choose rational $b<a_{\mathrm{bg}}<1/2$, a positive rational radius
$r_{\mathrm{bg}}$ contained in that neighborhood with
$C_{\mathrm{bg}}r_{\mathrm{bg}}\le1/2-a_{\mathrm{bg}}$, and an integer
$Q_{\mathrm{bg}}$ such that
$C_{\mathrm{bg}}/\sqrt Q\le a_{\mathrm{bg}}r_{\mathrm{bg}}/2$
for $Q\ge Q_{\mathrm{bg}}$. At the radius the scalar upper map is
strictly inward, so the ball is invariant.
The precise strict entry test is
$Q_m\ge Q_{\mathrm{bg}}$ and $\mathfrak e_m<r_{\mathrm{bg}}/2$.
Enumerate exact algebraic background iterates until this test holds.
Convergence proves termination; the scalar induction~\eqref{eq:scalar},
with $a_{\mathrm{bg}}>b$ and $Q^{-3/2}\le Q^{-1-b}$, then gives
$\mathfrak e_m\le A_0Q_m^{-b}$.
Sum over the four blocks. A singleton is identically zero.
\end{proof}

\section{Finite constant constructions}\label{app:constants}

\subsection{Jets and relative-prefix constants}

For formal variables $X_j$, the source polynomials for the five jet lines are
\begin{align*}
 \mathcal B_1&=0,&\mathcal B_2&=X_1^2,
 &\mathcal B_3&=3X_1X_2+X_1^3,\\
 \mathcal B_4&=4X_1X_3+3X_2^2+6X_1^2X_2+X_1^4,\\
 \mathcal B_5&=5X_1X_4+10X_2X_3+10X_1^2X_3
                 +15X_1X_2^2+10X_1^3X_2+X_1^5.
\end{align*}
Denote the actual jet constants by $A_{\mathrm j,k}$:
\[
 A_{\mathrm j,1}=1,\qquad
 A_{\mathrm j,k}=\max\left(1,
 \frac{J_{\mathrm d}\mathcal B_k(A_{\mathrm j,1},\ldots,A_{\mathrm j,k-1})}
                         {s_k-a_{\mathrm d}}\right),\quad2\le k\le5.
\]
Take $U_{\mathrm j}=5D_{\mathrm j}$ and
$A_X=\max(1,B_0,A_{\mathrm j,1},\ldots,A_{\mathrm j,5})$.
These are full operator-norm bounds.

From $f\ge c_{\mathrm m}Q^{-b_{\mathrm m}}$ and the two derivative
bounds $A_XQ^{U_{\mathrm j}}$, reciprocal differentiation gives
\[
 H_{\mathrm{inv}}=2U_{\mathrm j}+3b_{\mathrm m},\qquad
 A_{\mathrm{inv}}=c_{\mathrm m}^{-1}
       +2A_Xc_{\mathrm m}^{-2}+2A_X^2c_{\mathrm m}^{-3}.
\]
The inverse multiplier and both derivatives are bounded by
$A_{\mathrm{inv}}Q^{H_{\mathrm{inv}}}$.
There are at most $n$ factors in a path quotient, including its divided
numerator, and at most $n^2$ terms in a second product derivative.
Consequently one may take
\[
 k_{\mathrm p}=U_{\mathrm j}+(n-1)H_{\mathrm{inv}},\qquad
 C_r=n^2A_XA_{\mathrm{inv}}^{n-1}
\]
as its Hessian exponent and coefficient.
For the calibration vector use
\[
 C_{\log f}=2(A_Xc_{\mathrm m}^{-1}+A_X^2c_{\mathrm m}^{-2}),
 \qquad C_{\mathrm{cal}}=n^2C_{\log f}.
\]
The component exponent $2U_{\mathrm j}+2b_{\mathrm m}$ is at most $k_{\mathrm p}$.
The factor $n^2$ bounds the vector and $K^{-1}$ norm conversions.
Taylor's factor $1/2$ may be absorbed with slack by taking
\[
 A_{\mathrm p}=1+\frac{(n-1)(n-2)}2 B^{n-2}C_r+C_{\mathrm{cal}}.
\]

\subsection{Effective analytic bounds}

The graph of $\T$ is real algebraic with uniquely specified positive
branches: use a symmetric positive $P_N$ with
$P_N^2=(I+N)^T(I+N)$, upper positive-diagonal $R$ with $R^TR=P_N$,
and output $Y$ with $YR=RN$.
Positivity is expressed by principal minors and diagonal inequalities.
Differentiating these equations uses the invertible Sylvester operator
$V\mapsto P_NV+VP_N$ and the upper-triangular Cholesky operator
$V\mapsto R^TV+V^TR$. Higher derivatives have polynomial right sides
in lower ones.

On each specified compact domain, enumerate integer bounds for the
finitely many derivative components and decide the corresponding
real-algebraic sentences by effective quantifier elimination
\cite[Section 2.1, Theorem 2.1 and Section 2.1.1]{Basu}.
Compact analyticity proves termination.
For input dimension $d=n(n-1)/2$, coordinate bounds $M_j$ give a
multilinear norm bound $d^{(j+1)/2}M_j$; the rational enlargement
$d^{j+1}M_j$ suffices.
For removable quotients, the closure of the graph off the coordinate
planes is the graph of the analytic extension. Difference-quotient
limits specify its finite derivatives by real-algebraic formulas.
Logarithm derivatives are rational in positive multipliers; their
values need not be represented in an exponential field.

The domains have explicit margins. On the energy ball use
$\Sigma_{\mathrm{inv}}^{-1}$ as a lower singular-value bound.
In the local and coefficient domains use $\norm{tZ}\le1/16$.
The coefficient construction in Section~\ref{sec:entry} needs only a
finite list of zero/unit cross-coordinate evaluations and internal
derivatives. Direct Taylor remainders through a safe matrix derivative
order seven also suffice for that step. Five is the separate prefix
derivative count, not a universal count for every path-division estimate.

The background entry test is strict and algebraic; its finite search
terminates by the proved convergence. Later choices involve rational
powers and integer rounding. A dyadic witness for~\eqref{eq:thresholds}
is checked by clearing rational exponents. This proves constructibility,
not a favorable complexity bound. No general certified constant generator
has been assembled or executed.


\begin{thebibliography}{12}
\bibitem{HT}
H. Huang and T.-Y. Tam,
On the convergence of Aluthge sequence,
\emph{Operators and Matrices} \textbf{1} (2007), 121--141.
\href{https://doi.org/10.7153/oam-01-08}{doi:10.7153/oam-01-08}.
\bibitem{APS}
J. Antezana, E. R. Pujals and D. Stojanoff,
The iterated Aluthge transforms of a matrix converge,
\emph{Advances in Mathematics} \textbf{226} (2011), 1591--1620.
\href{https://doi.org/10.1016/j.aim.2010.08.012}{doi:10.1016/j.aim.2010.08.012}.
\bibitem{Izumi}
M. Izumi, A family of matrix flows converging to normal matrices,
\href{https://arxiv.org/abs/2602.11837v1}{arXiv:2602.11837v1} (2026).
\bibitem{SV}
W. Schmid and K. Vilonen, On the geometry of nilpotent orbits,
\emph{Asian Journal of Mathematics} \textbf{3} (1999), 233--274.
\href{https://arxiv.org/abs/math/0410033v1}{arXiv:math/0410033v1}
(deposited 2 October 2004).
\bibitem{OneLink}
R. Barritz, A calibrated Jordan-block crossover for the Aluthge transform,
preprint, Version 2, 27 October 2026.
\href{https://doi.org/10.5281/zenodo.23691759}{doi:10.5281/zenodo.23691759}.
\bibitem{Separated}
R. Barritz, Calibrated sequential mergers of three Jordan blocks under the
Aluthge transform, preprint, Version 3, 28 October 2026.
\href{https://doi.org/10.5281/zenodo.23708223}{doi:10.5281/zenodo.23708223}.
\bibitem{Balanced}
R. Barritz, Calibrated simultaneous mergers of three Jordan blocks under the
Aluthge transform, preprint, Version 1, 29 October 2026.
\href{https://doi.org/10.5281/zenodo.23771884}{doi:10.5281/zenodo.23771884}.
\bibitem{Transition}
R. Barritz, Uniform transition between simultaneous and sequential Jordan-block
mergers under the Aluthge transform, preprint, Version 1, 30 October 2026.
\href{https://doi.org/10.5281/zenodo.23815442}{doi:10.5281/zenodo.23815442}.
\bibitem{Quantitative}
R. Barritz, Quantitative bounds for the three-block Aluthge transition,
preprint, Version 2, 1 November 2026.
\href{https://doi.org/10.5281/zenodo.23863835}{doi:10.5281/zenodo.23863835}.
\bibitem{Basu}
S. Basu, Algorithms in real algebraic geometry: a survey,
author-hosted 37-page version, Section 2.1.
\url{https://www.math.purdue.edu/~sbasu/raag_survey2011_final.pdf}.
Bibliographic record:
\href{https://arxiv.org/abs/1409.1534}{arXiv:1409.1534} (2014).
\bibitem{AIMR}
R. Barritz, AI Assisted Mathematical Research Public Release Standard
(AIM-R Standard), version 2.6, editorial edition 2, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\bibitem{WritingGuide}
R. Barritz, Organization and readability of mathematical papers prepared with AI,
Version 1, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844043}{doi:10.5281/zenodo.23844043}.
\end{thebibliography}
\end{document}